\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arc colourings of symmetric digraphs without monochromatic sources or 2-paths},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{rust}{RGB}{153,70,45}
\newcommand{\sym}[1]{\overleftrightarrow{#1}}
\newcommand{\chit}{\chi'_{2,3}}

\title{Arc colourings of symmetric digraphs without monochromatic sources or 2-paths}
\author{Vamshi Jandhyala}
\date{31 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Colour the arcs of the symmetric digraph $\sym G$ of a graph $G$ so that no two arcs leaving a vertex share a colour and
no directed path $u\to v\to w$ with $u\ne w$ is monochromatic, and let $\chit(\sym G)$ be the least number of colours.
Kalinowski, Pilśniak and Prorok showed $\Delta(G)\le\chit(\sym G)\le\chi'(G)$ and conjectured that
$\chit(\sym G)=\chi'(G)$ for every graph. We prove the conjecture for every graph of maximum degree at most six. More
generally, if a colouring with $\Delta(G)$ colours uses at most six colours on the arcs of edges whose two arcs differ,
then $G$ is of Class~1. The proof groups the edges whose two arcs differ into ``disagreement blocks'' and reduces
the question to adding the graph of blocks to an auxiliary edge-coloured multigraph, recolouring allowed. After two
reductions (blocks with one edge, triangles of blocks), a Vizing fan argument shows that in a smallest set of block edges
that cannot be added, every edge $xy$ satisfies $2d(x)+d(y)\le 2h-5$, where $d$ is the degree in the graph of blocks
and $h$ is the number of colours that label blocks. We also prove the conjecture whenever the
disagreement blocks form a complete bipartite graph or a pseudoforest.
\end{abstract}

\section{The conjecture}

Let $G$ be a finite simple graph and $\sym G$ its symmetric digraph, in which each edge $uv$ becomes the two arcs
$u\to v$ and $v\to u$. Write $c(u,v)$ for the colour of the arc $u\to v$. Following Kalinowski, Pilśniak and Prorok
\cite{KPP23}, call an arc colouring \emph{proper of type $(2,3)$} if
\begin{itemize}
\item no monochromatic source: $c(u,v)\ne c(u,w)$ whenever $v\ne w$ are neighbours of $u$; and
\item no monochromatic 2-path: $c(u,v)\ne c(v,w)$ whenever $u\to v\to w$ is a directed path with $u\ne w$.
\end{itemize}
The two arcs of one edge may share a colour. Let $\chit(\sym G)$ be the least number of colours in such a colouring.
This is one of fifteen types of proper arc colouring studied in \cite{KPP23}, according to which of the 2-cycle, the
2-path, the source and the sink are forbidden to be monochromatic. Forbidding the monochromatic 2-cycle as well gives
incidence colouring \cite{Gu97}, whose chromatic number is at least $\Delta+1$ for every graph with an edge.

Copying a proper edge colouring onto both arcs of every edge gives a type-$(2,3)$ colouring, and the arcs leaving a
vertex of degree $\Delta$ need $\Delta$ colours. So \cite[Proposition~4.5]{KPP23}
\[
\Delta(G)\le\chit(\sym G)\le\chi'(G)\le\Delta(G)+1 .
\]
Hence $\chit(\sym G)=\chi'(G)$ for every graph of Class~1. If $G$ is regular of Class~2, then with $\Delta$ colours
every vertex sees all colours on its outgoing arcs, so each incoming arc must have the colour of the reverse arc, and
the colouring is a proper edge colouring; hence $\chit(\sym G)=\Delta+1$ there too. This led the authors to their
``bold conjecture''.

\begin{conjecture}[{\cite[Conjecture~4.6]{KPP23}}]\label{conj}
Every graph $G$ satisfies $\chit(\sym G)=\chi'(G)$.
\end{conjecture}

Equivalently: if $\sym G$ has a type-$(2,3)$ colouring with $\Delta(G)$ colours, then $G$ is of Class~1. Prorok's
thesis \cite[Hypothesis~2.40]{Pr25} restates the conjecture, the 2026 survey of Imrich, Kalinowski, Pilśniak and
Woźniak \cite[Table~1]{IKPW26} lists only general bounds, and the separate paper of Kalinowski, Pilśniak and Prorok on distinguishing colourings of other types \cite{KPP26} does not return to it. We have found
no other work on the conjecture.

Call an edge $uv$ \emph{agreeing} if $c(u,v)=c(v,u)$ and \emph{disagreeing} otherwise. A colouring with no
disagreeing edge is a proper edge colouring, so the whole difficulty lies in the disagreeing edges.

\begin{theorem}\label{thm:six}
Let $c$ be a type-$(2,3)$ colouring of $\sym G$ with $\Delta(G)$ colours. If at most six colours occur on the arcs of
disagreeing edges, then $G$ is of Class~$1$.
\end{theorem}

\begin{corollary}\label{cor:six}
Conjecture~\ref{conj} holds for every graph of maximum degree at most six.
\end{corollary}

\begin{proof}
A colouring with $\Delta\le6$ colours has at most six colours in all.
\end{proof}

The proof of Theorem~\ref{thm:six} gives an inequality for every number of colours (Theorem~\ref{thm:ineq}), and the
same reduction proves the conjecture for two structural families (Proposition~\ref{prop:pf} and
Theorem~\ref{thm:kmn}).

\paragraph{Plan.} Section~\ref{sec:blocks} groups the disagreeing edges at each vertex by incoming colour into blocks,
shows that it suffices to colour the graph $B$ of blocks from lists, and removes blocks of degree one and triangles.
Section~\ref{sec:fans} proves a degree inequality for an edge of a smallest uncolourable piece of $B$ by a Vizing fan
argument with a counting step of Hall type, and deduces Theorem~\ref{thm:six}. Section~\ref{sec:kmn} treats complete
bipartite block graphs by reserving colours on temporary edges. Section~\ref{sec:open} says where the argument stops at
seven colours.

\section{Disagreement blocks}\label{sec:blocks}

Throughout, $k=\Delta(G)$ and $c$ is a type-$(2,3)$ colouring of $\sym G$ with colours $[k]=\{1,\dots,k\}$. Write
$O_v=\{c(v,w):w\in N(v)\}$ for the outgoing colours at $v$; they are distinct, so $|O_v|=d(v)$.

\begin{lemma}\label{lem:inout}
If $uv$ is disagreeing, then $c(u,v)\notin O_v$. Consequently $d(v)<k$ at both ends of a disagreeing edge.
\end{lemma}

\begin{proof}
$c(u,v)\ne c(v,u)$ by assumption, and $c(u,v)\ne c(v,w)$ for $w\ne u$ because $u\to v\to w$ is a 2-path.
So $c(u,v)$ is one of the $k-d(v)$ colours outside $O_v$.
\end{proof}

The second statement is the observation of \cite{KPP23} quoted in Section~1: at a vertex of degree $\Delta$ every edge
agrees.

\begin{definition}
At a vertex $v$, group the disagreeing edges $uv$ by their incoming colour $c(u,v)$. Each nonempty group is a
\emph{block} $\beta=(v,a)$ with \emph{label} $a_\beta=a$. The \emph{block graph} $B$ has the blocks as vertices and, for
each disagreeing edge $uv$, an edge joining the block at $v$ containing $uv$ to the block at $u$ containing $uv$. The
\emph{palette} of $\beta=(v,a)$ is
\[
P_\beta=\{a\}\cup\{c(v,u): uv\in\beta\}.
\]
\end{definition}

Since $G$ is simple, so is $B$, and $d_B(\beta)$ is the number of edges in the block $\beta$. Figure~\ref{fig:block}
shows the picture.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small}]
  \coordinate (v) at (0,0);
  \coordinate (u1) at (-2.4,1.1); \coordinate (u2) at (-2.4,-1.1);
  \coordinate (w) at (2.6,0);
  \draw[->,thick,rust] (u1) to[bend left=12] node[above,sloped]{$a$} (v);
  \draw[->,thick,inkblue] (v) to[bend left=12] node[below,sloped]{$b_1$} (u1);
  \draw[->,thick,rust] (u2) to[bend right=12] node[below,sloped]{$a$} (v);
  \draw[->,thick,inkblue] (v) to[bend right=12] node[above,sloped]{$b_2$} (u2);
  \draw[->,thick,black!60] (v) to[bend left=12] node[above]{$e$} (w);
  \draw[->,thick,black!60] (w) to[bend left=12] node[below]{$e$} (v);
  \foreach \p in {v,u1,u2,w} \fill (\p) circle (2pt);
  \node[below right] at (v) {$v$};
  \node[left] at (u1) {$u_1$}; \node[left] at (u2) {$u_2$}; \node[right] at (w) {$w$};
  \node[align=left,anchor=west] at (4.0,0.2) {block $\beta=(v,a)$, $d_B(\beta)=2$\\[2pt]
     palette $P_\beta=\{a,b_1,b_2\}$\\[2pt] $vw$ agrees; $a\notin O_v=\{b_1,b_2,e\}$};
\end{tikzpicture}
\caption{The two disagreeing edges $u_1v$, $u_2v$ have the same incoming colour $a$ at $v$, so they form one block.
Its palette consists of its label $a$ and the outgoing colours $b_1,b_2$ along its edges.}
\label{fig:block}
\end{figure}

\begin{lemma}\label{lem:palette}
\begin{enumerate}
\item[(a)] If $\gamma$ is the neighbour of $\beta=(v,a)$ in $B$ along the edge $uv$, then $a_\gamma=c(v,u)$. So $P_\beta$
is the set of labels of the closed neighbourhood $N_B[\beta]$, these labels are distinct, and $|P_\beta|=d_B(\beta)+1$.
\item[(b)] The palettes of different blocks at one vertex $v$ are disjoint, and contain no colour of an agreeing edge
at $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The block at $u$ containing $uv$ is labelled by its incoming colour $c(v,u)$. The colours $c(v,u)$ for $uv\in\beta$
are distinct elements of $O_v$, and $a\notin O_v$ by Lemma~\ref{lem:inout}.
(b) Labels of blocks at $v$ are distinct by definition and lie outside $O_v$. The remaining palette colours are the
outgoing colours along the edges of each block, and distinct edges at $v$ have distinct outgoing colours. Colours of
agreeing edges at $v$ are outgoing colours along edges in no block.
\end{proof}

\subsection{From the block graph back to the graph}

Let $L$ be the set of labels; by Lemma~\ref{lem:palette}(a) it is also the set of colours on arcs of disagreeing edges,
and every palette is contained in $L$. Let $h=|L|$.

We build a loopless multigraph $M$, properly edge coloured with $[k]$, in which every block becomes a terminal vertex.
Keep the vertices of $G$ and its agreeing edges, each with the common colour of its two arcs. For each block
$\beta=(v,a)$ add two new vertices $z_\beta$ and $t_\beta$, join $v$ to $z_\beta$ by $|P_\beta|$ parallel edges coloured
with the colours of $P_\beta$, and join $z_\beta$ to $t_\beta$ by $k-|P_\beta|$ parallel edges coloured with the colours
of $[k]\setminus P_\beta$. By Lemma~\ref{lem:palette}(b) this colouring is proper at $v$; it is proper at $z_\beta$ and
$t_\beta$ by construction. The colours missing at $t_\beta$ are exactly $P_\beta$, and $z_\beta$ sees all $k$ colours.
Identify each block $\beta$ with its terminal $t_\beta$, so that the edges of $B$ become uncoloured edges between
terminals.

\begin{lemma}\label{lem:lift}
If the multigraph $M\cup B$ has a proper $k$-edge-colouring (in which the edges of $M$ may receive new colours), then
$G$ is of Class~$1$.
\end{lemma}

\begin{proof}
Fix such a colouring. The vertex $z_\beta$ has degree $k$, so it sees every colour once. Let $Q_\beta$ be the set of
colours now on the bundle $vz_\beta$ and $Q'_\beta$ those on the bundle $z_\beta t_\beta$; they partition $[k]$. The
edges of $B$ at $t_\beta$ avoid $Q'_\beta$, so their colours lie in $Q_\beta$. Colour each agreeing edge of $G$ with its
colour in $M$ and each disagreeing edge $uv$ with the colour of the corresponding edge of $B$. At a vertex $v$ of $G$
the colours on the agreeing edges and on the bundles $vz_\beta$ are distinct, the edges of a block $\beta$ have
distinct colours in $Q_\beta$, and the sets $Q_\beta$ for different blocks at $v$ are disjoint. So the colouring of $G$
is proper.
\end{proof}

The Lean formalisation proves the list form of Lemma~\ref{lem:lift}: if every disagreeing edge receives a colour lying
in the palettes of both its blocks, distinct within each block, then keeping the colours of the agreeing edges gives a
proper edge colouring of $G$. The multigraph form is what allows recolouring.

\subsection{Two reductions and the head-label colouring}

\begin{lemma}\label{lem:reduce}
\begin{enumerate}
\item[(a)] If a block $\beta=(v,a)$ consists of one edge $uv$, recolouring $v\to u$ with $a$ gives a type-$(2,3)$
colouring in which $uv$ agrees.
\item[(b)] If three blocks at $p,q,r$ form a triangle in $B$, recolouring both arcs of each edge of the triangle with the
label of the block at the opposite corner gives a type-$(2,3)$ colouring in which the three edges agree.
\end{enumerate}
In both cases every other arc keeps its colour, so the blocks not involved keep their labels and edges, and no new
label appears.
\end{lemma}

\begin{proof}
(a) The new colour $a=c(u,v)$ is not in $O_v$, so the arcs leaving $v$ stay distinct. A 2-path $x\to v\to u$ with $x\ne u$
has $c(x,v)\ne a$ because $\beta$ has no other edge. A 2-path $v\to u\to w$ with $w\ne v$ has $c(u,w)\ne c(u,v)=a$ because
the arcs leaving $u$ are distinct.

(b) Let the labels be $a_p,a_q,a_r$, so that $c(q,p)=c(r,p)=a_p$ and similarly at $q$ and $r$. The new colouring is
$c'(x,y)=c(x,\sigma_x(y))$, where $\sigma_x$ exchanges the other two corners when $x$ is a corner and is the identity
otherwise. For instance $c'(p,q)=c(p,r)=a_r=c(q,r)=c'(q,p)$, so the triangle edges agree. The map $\sigma_x$ permutes
the neighbours of $x$, so no source becomes monochromatic. For a 2-path $x\to y\to z$ with $x\ne z$: if $y$ is not a
corner nothing changes. If $y$ and $x$ are corners, $c'(x,y)=c(y,\sigma_y(x))$ by the label identities, and
$c'(y,z)=c(y,\sigma_y(z))$ with $\sigma_y(x)\ne\sigma_y(z)$. If $y$ is a corner and $x$ is not, $c'(x,y)=c(x,y)$ and
$c'(y,z)=c(y,\sigma_y(z))$ with $\sigma_y(z)\ne x$, since $\sigma_y$ is an involution fixing $x$.
\end{proof}

Each reduction removes disagreeing edges, so after finitely many we reach a colouring whose block graph has minimum
degree at least two and no triangle, or is empty. Call such a block graph \emph{reduced}.

\begin{lemma}[head labels]\label{lem:head}
Let $F$ be a subgraph of $B$ with an orientation in which every block has in-degree at most one. Colour each edge of $F$
oriented $\beta\to\gamma$ with the label $a_\gamma$. Then the edges of $F$ can be added to $M$ with these colours,
without recolouring anything.
\end{lemma}

\begin{proof}
The colour $a_\gamma$ lies in $P_\beta\cap P_\gamma$ by Lemma~\ref{lem:palette}(a), so it is missing at both terminals.
At a block $\gamma$ the incoming edge (if any) has colour $a_\gamma$ and the outgoing edges to $\delta$ have the labels
$a_\delta$; these labels are distinct by Lemma~\ref{lem:palette}(a).
\end{proof}

In terms of $G$, the colouring of Lemma~\ref{lem:head} gives each disagreeing edge the colour of its forward arc. A
graph has an orientation with every in-degree at most one exactly when every component has at most as many edges as
vertices, that is, when it is a pseudoforest \cite{Ha65}.

\begin{proposition}\label{prop:pf}
If the block graph of a type-$(2,3)$ colouring with $\Delta(G)$ colours is a pseudoforest, then $G$ is of Class~$1$.
\end{proposition}

\begin{proof}
Lemmas~\ref{lem:head} and~\ref{lem:lift}.
\end{proof}

This covers in particular every colouring in which each vertex of $G$ has at most two disagreeing edges.

\section{Fans and the case of six labels}\label{sec:fans}

\subsection{Restricting to the labels}

Let $M_L$ be the submultigraph of $M$ formed by the edges with colours in $L$. A proper $L$-colouring of $M_L\cup B$
extends to a proper $[k]$-colouring of $M\cup B$ by restoring the other edges with their old colours. In $M_L$ the
terminal $t_\beta$ has degree $h-|P_\beta|=h-1-d_B(\beta)$, since its edges are coloured by $L\setminus P_\beta$, and
its missing colours are exactly $P_\beta$.

Suppose $M_L\cup B$ has no proper $h$-edge-colouring with colours $L$ (recolouring of $M_L$ allowed). Choose an
inclusion-minimal nonempty set $R\subseteq E(B)$ such that $M_L\cup R$ has no proper $h$-edge-colouring.

\subsection{Vizing fans}

We use the standard fan argument of Vizing \cite{Vi64}; see \cite[Chapter~2]{SSTF12}. Let $N$ be a loopless multigraph
with no proper $h$-edge-colouring, let $xy\in E(N)$ with $d_N(x)\le h$, and let $\varphi$ be a proper $h$-edge-colouring
of $N-xy$. Then $x$ misses at least one colour. For a
vertex $w$ write $m(w)$ for the set of colours missing at $w$. A \emph{fan at $x$} is a sequence $f_0=y,f_1,\dots,f_s$
of distinct neighbours of $x$ such that for each $i\ge1$ the colour $\varphi(xf_i)$ of a chosen edge $xf_i$ lies in
$m(f_j)$ for some $j<i$.

\begin{lemma}\label{lem:fan}
\begin{enumerate}
\item[(a)] The sets $m(x),m(f_0),\dots,m(f_s)$ are pairwise disjoint.
\item[(b)] If $d\in m(f_r)$ and $\alpha\in m(x)$, then the component of the subgraph coloured $d,\alpha$ that contains
$x$ is a path from $x$ to $f_r$. Exchanging $d$ and $\alpha$ on it keeps $f_0,\dots,f_s$ a fan, and the only missing
sets that change are $m(x)$ and $m(f_r)$, in which $d$ and $\alpha$ are exchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $\alpha\in m(x)\cap m(f_i)$. Follow the chain $i=i_0>i_1>\dots>i_t=0$ with
$\varphi(xf_{i_r})\in m(f_{i_{r+1}})$. Give $xf_{i_0}$ the colour $\alpha$, and for $r\ge0$ give $xf_{i_{r+1}}$ the old
colour of $xf_{i_r}$ (so $xy$ gets the old colour of $xf_{i_{t-1}}$). Each vertex $f_{i_r}$ receives a colour that was
missing there, and $x$ gains only $\alpha$, so $N$ is coloured: a contradiction. Next suppose $d\in m(f_i)\cap m(f_j)$
with $i<j$, and take $\alpha\in m(x)$. By the first part $x$ has an edge coloured $d$ and $f_i,f_j$ have edges coloured
$\alpha$, so all three are ends of paths in the subgraph coloured $d,\alpha$, and some component $P$ contains one of
$f_i,f_j$ but not $x$. Exchange $d$ and $\alpha$ on $P$ and let $f_r$ be the member of smallest index on $P$ that missed
$d$. No edge at $x$ changes, and no earlier member changes its missing set (it would have to miss $d$ or $\alpha$). So
$f_0,\dots,f_r$ is a fan in which $f_r$ misses $\alpha\in m(x)$, contrary to the first part.

(b) Both $x$ and $f_r$ have degree one in the subgraph coloured $d,\alpha$. If they lay in different components,
exchanging the colours on the component of $f_r$ would leave $x$ untouched and make $f_r$ miss $\alpha$; by (a) no other
member misses $d$ or $\alpha$, so the fan survives, contradicting (a). After the exchange on the path from $x$, the only
edge at $x$ that changes is the one coloured $d$, which becomes $\alpha$; if it is a fan edge $xf_q$, then its colour $d$
was missing at $f_r$ with $r<q$, and $\alpha$ is now missing at $f_r$. Interior vertices keep their missing sets.
\end{proof}

\subsection{The degree inequality}

\begin{lemma}[local inequality]\label{lem:local}
Let $N$, $xy$ and $\varphi$ be as above, with $d(x)=d(y)=h-1$. Mark $a$ edges at $x$ and $b$ edges at $y$, other than
$xy$, whose other ends are $a+b$ distinct vertices outside $\{x,y\}$, each of degree $h-1$. Let $l=h-2-a$ be the number
of unmarked edges at $x$ other than $xy$. Then
\[
b\le 2(l-2).
\]
\end{lemma}

\begin{proof}
Among all proper colourings of $N-xy$ and all fans at $x$ whose chosen edges after $xy$ are marked edges, choose one
with the longest fan $f_0=y,f_1,\dots,f_s$. Since the marked ends are distinct, each marked neighbour has exactly one
marked edge, and the chosen edges are exactly the marked edges to members. Every marked neighbour $u$ misses exactly one colour, written $m(u)$;
$m(x)$ and $m(y)$ have two colours each. Write $A=m(x)$ and $W=m(f_0)\cup\dots\cup m(f_s)$, so $|W|=s+2$ by
Lemma~\ref{lem:fan}(a), and for $r\in W$ let $w_r$ be the member missing $r$.

The fan edges carry $s$ distinct colours of $W$. The other two colours of $W$, forming a set $D$, are present at $x$; an
edge of such a colour cannot be marked, since it is not the marked edge of a member and otherwise its end could be
added to the fan. So they lie on unmarked edges, and
$l\ge2$. Let $P$ be the colours of the other $l-2$ unmarked edges at $x$, and $Q$ those of the $a-s$ marked edges at $x$
outside the fan. Counting the $h$ colours at $x$ shows that $A\cup W$, $P$, $Q$ partition $L$. For $e\in Q$ let $t_e$ be
the marked neighbour of $x$ joined by the edge of colour $e$.

\emph{Claim 1.} If $r\in D$ and $g\in Q$, the component of the subgraph coloured $r,g$ that contains $x$ ends at $w_r$.
Otherwise exchange the colours on it. No fan edge has colour $r$ or $g$, the only member missing $r$ or $g$ is $w_r$, and
the edge $xt_g$ now has colour $r\in m(w_r)$, so $t_g$ extends the fan: a contradiction with maximality.

\emph{Claim 2.} Let $yz$ be marked, with colour $e$. Then
\[
e\in A\cup W\ \Longrightarrow\ m(z)\in P,\qquad\qquad e\in Q\ \Longrightarrow\ m(z)\in P\ \text{or}\ m(t_e)\in P.
\]
Every exchange below on the component of $z$ or of $t$ avoids $x$ and every member missing one of its two colours,
and $yz$ (and $xt_e$) keep their colours; so it leaves the fan, $A$, $W$, $D$, $P$ and $Q$ unchanged. The two other
operations (an exchange on a path from $x$, and recolouring $xt$) are treated where they occur: they keep a fan of the
same length, made of marked edges, and keep $P$, which is all the argument uses.

Let $e\in A$. Then $x,z$ is a fan at $y$ (the edge $yz$ has a colour missing at $x$), so $m(z)\notin A$ by
Lemma~\ref{lem:fan}(a) with the roles of $x$ and $y$ exchanged. If $m(z)=f\in W$, take $\alpha\in A\setminus\{e\}$; the path coloured $f,\alpha$
from $x$ ends at $w_f$ by Lemma~\ref{lem:fan}(b), so exchanging on the component of $z$ makes $z$ miss $\alpha\in A$,
which was just excluded. If $m(z)=g\in Q$, take any $r\in D$; by Claim~1 exchanging $r,g$ on the component of $z$ makes
$z$ miss $r\in W$, excluded. So $m(z)\in P$.

Let $e\in W$, missing at $w_e\ne y$. If $m(z)=f\in A$, exchange $e,f$ on the path from $x$ to $w_e$
(Lemma~\ref{lem:fan}(b)); it does not contain $z$, an end of another such path, so $yz$ keeps colour $e$. The fan
survives with the same length, $P$ and $Q$ do not change, and now $e$ lies in $m(x)$ and $f$ in $W$, which is the case
just excluded. If $m(z)=f\in W$,
then $f\ne e$; exchange $f$ with some $\alpha\in A$ on the component of $z$ to reach $m(z)\in A$. If $m(z)=g\in Q$,
exchange $g$ with some $r\in D\setminus\{e\}$ on the component of $z$ (Claim~1) to reach $m(z)\in W\setminus\{e\}$. So
$m(z)\in P$.

Let $e\in Q$, write $t=t_e$, and suppose neither $m(z)$ nor $m(t)$ is in $P$. If $m(t)=g\in Q$, exchange $g$ with some
$r\in D$ on the component of $t$ (Claim~1). If now $m(t)=d\in W$, exchange $d$ with some $\alpha\in A$ on the component
of $t$ (Lemma~\ref{lem:fan}(b)). These exchanges use no colour of $P$, so $m(z)$ stays outside $P$, and they do not
touch the edges coloured $e$. Now $t$ misses $\alpha\in A$: recolour $xt$ with $\alpha$. This does not change the fan,
its length, $D$ or $P$, and now $e$ is missing at $x$ while $yz$ still has colour $e$ and $m(z)\notin P$. This
contradicts the first case.

\emph{Claim 3 (Hall).} For each marked edge $yz$ whose colour $e$ is not in $P$, let $L_z$ be the set of members of $P$
among the two entries $(e,m(z))$ if $e\in A\cup W$, or $(m(t_e),m(z))$ if $e\in Q$. By Claim~2 each $L_z$ is nonempty.
Then any $j$ of these sets have at least $j$ elements in their union.

Suppose not, and among all choices of colouring, maximal fan and family take a violating family of the least size $j$.
Then $j\ge2$, the union $U$ has exactly $j-1$ colours, and each colour of $U$ lies in at least two of the sets, for
otherwise deleting a set would give a smaller violating family. So at least $2(j-1)$ of the $2j$ entries lie in $P$, and
at most two lie outside. Pick $p\in U$ and a colour $r\in A\cup D$ that is not an entry; there is one, since
$|A\cup D|=4$ and $A\cup D$ is disjoint from $P$. Exactly one vertex $v_r$ among $x$ and the members misses $r$: $x$ if
$r\in A$, $w_r$ if $r\in D$. Exchange $p$ and $r$ on every component of the subgraph coloured $p,r$ except the one
containing $v_r$.

Neither colour is on a fan edge, and no member other than $v_r$ misses $p$ or $r$, so the fan survives. If $r\in A$ the
component of $x$ is untouched; if $r\in D$ both colours lie on unmarked edges at $x$ and at most swap there. So $A$, $W$,
$D$, $P$, $Q$ are unchanged, and the $j$ edges at $y$ keep their colours: an entry $e\in A\cup W$ is neither $r$ nor
$p$, and a colour in $Q$ is neither. Each entry equal to $p$ is the missing colour of a marked vertex; these vertices
are distinct ends of paths coloured $p,r$, and at most one of them lies on the untouched component, whose other end is
$v_r$. All the others now miss $r\notin P$. No entry was $r$, so no set gains a colour. Thus at most one set still
contains $p$; deleting it (or any set, if none contains $p$) leaves $j-1$ sets whose union has at most $j-2$ colours,
contradicting the minimality of $j$.

By Claim~3 and Hall's theorem the marked edges at $y$ with colours outside $P$ have distinct representatives in $P$, so
there are at most $|P|$ of them. The marked edges at $y$ with colours in $P$ number at most $|P|$ because their colours
are distinct. Hence $b\le2|P|=2(l-2)$.
\end{proof}

\begin{theorem}\label{thm:ineq}
Let $B$ be reduced, $R$ as above, and $xy\in R$. Then
\[
2d_B(x)+d_B(y)\le 2h-5\qquad\text{and}\qquad d_B(x)+2d_B(y)\le 2h-5 .
\]
In particular every block incident with $R$ has $d_B\le h-4$.
\end{theorem}

\begin{proof}
Let $N_0=M_L\cup R$. By minimality, $N_0-xy$ has a proper colouring. In $N_0$ the terminal $x$ has degree
$h-1-d_B(x)+d_R(x)$. Add $d_B(x)-d_R(x)$ pendant edges at $x$ to new vertices, and likewise at $y$, so both have degree
$h-1$, and mark all edges at $x$ and $y$ that come from $R$ or are pendant, except $xy$. Their other ends are distinct:
the $R$-neighbours of $x$ and of $y$ are different because $B$ has no triangle, and the pendant ends are new. Add pendant
edges at each marked end to bring its degree to $h-1$. Extend the colouring of $N_0-xy$ to the new edges with free colours: each marked end is a terminal of degree at most
$h-1$ or a new pendant vertex, with all its edges coloured, and $x$ and $y$ each keep two free colours.
The resulting multigraph $N$ has no proper $h$-edge-colouring, since deleting the pendant edges from one would colour
$N_0$. Lemma~\ref{lem:local} applies with $a=d_B(x)-1$, $b=d_B(y)-1$ and $l=h-1-d_B(x)$, giving
$d_B(y)-1\le2(h-3-d_B(x))$, which is the first inequality; the second follows by symmetry. Since $B$ is reduced,
$d_B(y)\ge2$, so $2d_B(x)\le 2h-7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
By Lemma~\ref{lem:reduce} we may assume $B$ is reduced; the reductions do not create labels, so $h\le6$. If $B$ is empty,
$c$ is a proper edge colouring. Otherwise suppose $M_L\cup B$ has no proper $L$-colouring and take $R$ as above. By
Theorem~\ref{thm:ineq} every block incident with $R$ has $d_B\le h-4\le2$, so $R$ has maximum degree at most two and is a
pseudoforest. The head-label colouring of Lemma~\ref{lem:head}, added to $M_L$ with its original colouring (where each terminal
again misses exactly its palette), colours $M_L\cup R$: a contradiction.
So $M_L\cup B$ has a proper $L$-colouring, hence $M\cup B$ has a proper $k$-colouring, and $G$ is of Class~1 by
Lemma~\ref{lem:lift}.
\end{proof}

\section{Complete bipartite block graphs}\label{sec:kmn}

Theorem~\ref{thm:ineq} limits the degrees in $B$, but dense block graphs can also be handled directly. The idea is to
keep a colour free at two vertices at once by putting it, temporarily, on an extra edge between them: later
recolourings may change that colour, but deleting the edge always frees a common colour at both ends.

\begin{lemma}\label{lem:two}
Let $N$ be a properly $k$-edge-coloured loopless multigraph, and let $x,y,u_1,\dots,u_m$ be distinct vertices such that,
for distinct colours $p,q,h_1,\dots,h_m$, the colours $p,h_1,\dots,h_m$ are missing at $x$, the colours $q,h_1,\dots,h_m$
at $y$, and $p,q$ at every $u_i$. Then the $2m$ edges $xu_i,yu_i$ can be added, after recolouring $N$ using only these
colours, so that the result is properly coloured.
\end{lemma}

\begin{proof}
Put pendant edges on any further missing colours of this list at the displayed vertices, and delete them at the end.
First treat $p$, then $q$; let $d$ be the colour being treated. While at least two vertices $u_i$ still miss $d$, take a
colour $h_j$ not used before and look at the paths coloured $d,h_j$. The displayed vertices that miss exactly one of the
two colours are those $u_i$ (none of which misses $h_j$) and the opposite centre ($y$ if $d=p$, $x$ if $d=q$); the
other centre misses both. If two of these $u_i$ are joined by a path, exchange the colours on it. Otherwise each of their
paths ends at the opposite centre or outside the displayed vertices, and at most one ends at the centre; exchange the
colours on one path ending outside, and on a second one too if at least three $u_i$ miss $d$. Each step turns $d$ into
$h_j$ at one or two of the $u_i$ and changes nothing else at the displayed vertices; stop when at most one $u_i$ misses
$d$. Each round uses $\lfloor m/2\rfloor$ colours $h_j$, so both rounds together use at most $m$.

Now each $u_i$ misses two distinct colours, each $h_j$ is missing at no more than two of the $u_i$, and $p$ and $q$ at no
more than one each. The bipartite graph joining each $u_i$ to its two missing colours has maximum degree two. Label its
edges $x$ and $y$ alternately along each path and cycle, with the edge at $p$ (if any) labelled $x$ and the edge at $q$
labelled $y$; if $p$ and $q$ lie on one path it has even length, since both ends are colours, so the two demands agree.
Colour $xu_i$ with its colour labelled $x$ and $yu_i$ with its colour labelled $y$. Each colour is labelled $x$ at most
once and $y$ at most once, the colours labelled $x$ lie in $\{p,h_1,\dots,h_m\}$ and those labelled $y$ in
$\{q,h_1,\dots,h_m\}$, and every $u_i$ gets two different colours.
\end{proof}

\begin{theorem}\label{thm:kmn}
If the block graph of a type-$(2,3)$ colouring with $\Delta(G)$ colours is complete bipartite, then $G$ is of Class~$1$.
\end{theorem}

\begin{proof}
Let $B$ have parts $X$ and $U$ with $|U|=m$. Any two blocks lie in a common closed neighbourhood, so all labels are
distinct by Lemma~\ref{lem:palette}(a), and $P_x=\{a_x\}\cup\{a_u:u\in U\}$ for $x\in X$,
$P_u=\{a_u\}\cup\{a_x:x\in X\}$ for $u\in U$. Split $X$ into pairs $\{x_1,y_1\},\dots,\{x_n,y_n\}$ and possibly one
leftover block $z$. Add to $M$, all coloured:
\begin{itemize}
\item the edges $zu$ for $u\in U$, coloured $a_u$;
\item for each pair $i$, $m$ parallel temporary edges $x_iy_i$ coloured $a_u$ ($u\in U$), a pendant edge coloured
$a_{x_i}$ at $x_i$ and at every $u\in U$, and a pendant edge coloured $a_{y_i}$ at $y_i$ and at every $u\in U$.
\end{itemize}
This is proper: at $x_i$ these edges use each colour of $P_{x_i}$ once; at $u$ they use the labels of the paired blocks once
each and, if $z$ exists, $a_u$ once; at $z$ they use the distinct labels $a_u$. Now process the pairs in order. At step $i$ delete the
temporary and pendant edges of pair $i$. The vertex $x_i$ had degree $k$, so its missing colours are now the colours of
the deleted edges: $a_{x_i}$ together with the $m$ current colours $H_i$ of the temporary edges, which are also missing
at $y_i$; similarly $y_i$ misses $a_{y_i}$ and $H_i$, and every $u$ misses $a_{x_i}$ and $a_{y_i}$. Apply
Lemma~\ref{lem:two} with $p=a_{x_i}$, $q=a_{y_i}$ and $\{h_1,\dots,h_m\}=H_i$.

This needs $a_{x_i},a_{y_i}\notin H_i$ and the pendant edges of pair $i$ still to carry $a_{x_i},a_{y_i}$. Both follow
because the recolourings at steps $1,\dots,i-1$ use only colours in $T_i=\{a_u:u\in U\}\cup\{a_{x_j},a_{y_j}:j<i\}$: by
induction, the temporary edges of pair $j$ start with colours in $T_j$, an exchange of two colours of $T_j$ keeps them
in $T_j$, and step $j$ uses $a_{x_j},a_{y_j}$ and $H_j\subseteq T_j$. The labels being distinct, $a_{x_i},a_{y_i}\notin
T_i$. After the last pair every edge of $B$ is coloured, and Lemma~\ref{lem:lift} applies.
\end{proof}

\section{Seven colours and beyond}\label{sec:open}

For $h=7$, Theorem~\ref{thm:ineq} still allows blocks of degree two and three on $R$, and allows two blocks of
degree three to be adjacent, since $2\cdot3+3=9=2h-5$. We do not know how to colour such an $R$. For larger $h$ the inequality allows adjacent
blocks of larger degree. The obstruction is local: an unfinished repair may need one colour to stay free at three
vertices, and the temporary edge of Section~\ref{sec:kmn} protects only two. We have no counterexample, and
Conjecture~\ref{conj} remains open from $\Delta=7$.

As a check on the statements, two independent computer searches over the $995$ connected graphs on two to seven
vertices find the $40$ graphs of Class~2 counted in OEIS A099438 \cite{OEIS} and no type-$(2,3)$ colouring of any of
them with $\Delta$ colours. Every such graph has $\Delta\le6$, so Corollary~\ref{cor:six} predicts that no
counterexample exists among them.

\paragraph{Formal proofs.} The elementary layer is formalised in Lean~4 with Mathlib: the two inequalities
$\Delta\le\chit\le\chi'$ of \cite[Proposition~4.5]{KPP23} (Vizing's bound $\chi'\le\Delta+1$ is cited, not
formalised); Lemma~\ref{lem:inout}; the fact that a type-$(2,3)$ colouring with $k$ colours of a graph of minimum degree
$k$ is a proper edge colouring (from which the claim for regular Class~2 graphs follows); the list form of
Lemma~\ref{lem:lift}; Lemma~\ref{lem:reduce}; and the head-label colouring for an orientation of all disagreeing edges
with in-degree at most one in each block, which gives Proposition~\ref{prop:pf} together with the cited
characterisation of pseudoforests. The fan argument of
Section~\ref{sec:fans} and Section~\ref{sec:kmn} rest on Kempe-chain exchanges in multigraphs, for which Mathlib has
no library, and are proved here on paper only.

\paragraph{Data and code.} The Lean files, their axiom report and mutation suite, and both searches are in the folder
\texttt{symmetric-digraph-arc-colourings} of the repository \url{https://github.com/jvvk/mathematics}, tag
\texttt{symmetric-digraph-arc-colourings-v1}, archived as
\href{https://doi.org/10.5281/zenodo.25848955}{doi:10.5281/zenodo.25848955}.

\paragraph{Acknowledgement.} The author used AI tools in this work. OpenAI's Codex (gpt-6.3-astra) found the reduction
to blocks, Lemma~\ref{lem:local}, Theorem~\ref{thm:ineq} and the argument of Section~\ref{sec:kmn}. Anthropic's Claude
(Opus~5.5) checked every proof independently, wrote the Lean formalisation and drafted the text. The author is
responsible for the content.

\end{document}